\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsfonts,amsmath,amsthm}
\usepackage{anysize}
\usepackage{color,mathrsfs,txfonts,latexsym,indentfirst,microtype}
\usepackage{needspace}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{
colorlinks=true,
linkcolor=blue,
citecolor=blue,
urlcolor=blue,
linktoc=all,
pdftitle={Lossless Strichartz estimates and observability on arbitrary flat tori},
pdfauthor={Ziming Wang},
pdfsubject={Lossless Strichartz estimates and observability on arbitrary flat tori},
pdfkeywords={Schrodinger equation, flat torus, Strichartz estimates, heat flow, observability, rough potentials}
}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\AtBeginDocument{%
\setlength{\abovedisplayskip}{9pt plus 2pt minus 3pt}%
\setlength{\belowdisplayskip}{9pt plus 2pt minus 3pt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\diag}{diag}

\newcommand{\Q}{\mathbb Q}

\begin{document}
\title{\bfseries\Large Lossless Strichartz estimates and observability on arbitrary flat tori%
\footnotetext{\hspace{-0.35cm}2020 \textit{Mathematics Subject Classification}.
Primary 35Q41. Secondary 35B45, 35R15, 42B37, 93B07.\endgraf
\textit{Key words and phrases.}\ Schr\"odinger equation, flat torus,
Strichartz estimates, heat flow, observability, rough potentials.}}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\maketitle
\vspace{-0.8cm}
\begin{center}
\begin{minipage}{13cm}
{\small\textbf{Abstract}\quad
We prove a local lossless $L^2$ to $L^p$ Strichartz estimate on every
flat torus of dimension $d\ge2$ for $2<p<2+2/d$. For a real positive
definite frequency matrix the bound is uniform under a fixed lower
ellipticity bound. We extend Yang's heat flow argument for rational
quadratic forms by allowing errors of the order of the squared minimum
frequency separation. A continuous modulation controls these errors
under translations along thin frequency slabs. As a consequence, the
Schr\"odinger equation with a real potential in $L^{4d+2}$ is
observable on every set of positive space-time measure in a bounded
time interval. The observability bound is uniform on compact sets of
metrics and for arbitrary constant drifts. This answers the higher-dimensional bounded-potential question
highlighted by Bourgain, Burq and Zworski, including irrational tori.
}
\end{minipage}
\end{center}

\begingroup
\fontsize{10pt}{10.6pt}\selectfont
\makeatletter
\renewcommand*\l@section[2]{%
\addpenalty{-\@highpenalty}\vskip 3.5pt\relax
\begingroup\bfseries\@dottedtocline{1}{0pt}{1.5em}{#1}{#2}\endgroup}
\makeatother
\tableofcontents
\endgroup

\Needspace{14\baselineskip}
\section{Introduction}
\subsection{Background and motivation}
On a compact flat torus, can one recover the $L^2$ norm of a
Schr\"odinger wave from its restriction to an arbitrary nonempty open
set during a fixed time interval? Bourgain, Burq and Zworski
\cite[Theorem~2]{BBZ} treated real $L^2$ potentials on two-dimensional
rectangular tori, allowing irrational aspect ratios. They highlighted the question of
bounded potentials in higher dimensions, tracing it to Burq and Zworski. See Anantharaman and Maci\`a \cite{AM} for the semiclassical approach,
Bourgain
\cite{Bourgain} for a three-dimensional result and Burq and Zhu
\cite{BZ} for a detailed account of earlier work.

Burq and Zhu \cite[Conjecture~1.1]{BZ} considered observations on a
measurable set of positive space-time measure. On the standard torus
their Theorems~1.8 and 1.11 imply that a free Strichartz estimate
at any exponent strictly larger than two suffices. This implication
was explicitly noted by Wang and Xiong \cite[p.~4]{WX}. Yang
\cite[Theorem~1.7]{Yang} obtained such estimates for rational positive
definite forms, integrated with normalized time measure over a full
period. In particular, the results of \cite{BZ,Yang} together already
give the bounded-potential assertion on the standard torus.
Indeed one takes the identity form and a unit period in Yang's
normalization. H\"older's inequality then bounds multiplication of
a free wave by an $L^{2p/(p-2)}$ function into $L^2$. Density of
trigonometric polynomials places all bounded multipliers in the
closure required in \cite[Theorem~1.8]{BZ}. More precisely, taking
$p=2+2/d$ for $d\ge2$ gives this inclusion for $L^{2d+2}$.
On the standard torus without drift this already suffices for
$V\in L^{2d+2}$ and $w\in L^{d+1}$ in the notation below. Restrict
$\sqrt w$ to a time subinterval of positive weighted mass and length
less than $2\pi$, and translate its closure inside $(-\pi,\pi)$ to
meet the time support requirement in \cite[(1.6)]{BZ}.

The bounded-potential conclusion for a fixed positive multiple of
a rational form without drift also follows by lifting to a standard
torus. Indeed, rational diagonalization and the four-square theorem
give a full column rank integer matrix $A$ with $A^TA=MG$ for some
$M>0$. Write $Jf(y)=f(A^Ty)$ for the isometric pullback under the
surjective torus homomorphism. Then
$(-\Delta_y+MJV)Jf=MJ(Q_G(D)+V)f$. Apply standard observability with
the lifted potential and the observation set pulled back by
$(t,y)\mapsto(Mt,A^Ty)$. This argument gives no uniform control as
the rational form varies.

For general metrics the period in a rational approximation can tend
to infinity. A normalized estimate on $[0,L]$ gives a factor $L^{1/p}$
when restricted directly to $[0,1]$. We keep $L$ fixed and round the
individual time frequencies to multiples of $1/L$. This introduces an
error into the quadratic equation for the frequencies. We show that
the rank induction of \cite[Section~6]{Yang} is stable under such
errors at the exponents needed here.

\subsection{Main results}
Write $\T_l^d=\R^d/(l\Z)^d$ with Haar probability measure,
$e(s)=\exp(2\pi i s)$ and $Q_G(k)=k^TGk$.
\begin{theorem}\label{strich}
Let $d\ge2$, $2<p<2+2/d$, $\lambda>0$ and $I$ a bounded interval.
For every real symmetric matrix $G\ge\lambda I_d$ and
$a\in\ell^2(\Z^d)$,
\begin{equation}\label{free}
 \left\|\sum_{k\in\Z^d}a_k e(k\cdot x-tQ_G(k))\right\|_{L^p(I\times\T_1^d)}
 \le C_{d,p,\lambda,|I|}\|a\|_2.
\end{equation}
\end{theorem}

The constant is independent of the largest eigenvalue of $G$.
A real linear term in $Q_G$ can be removed by a spatial translation
at each time. We use only an open range of exponents below $2+2/d$.
Wang and Xiong \cite{WX} treated the $L^4$ estimate in dimension
two for diagonal irrational forms with a loss depending on the
frequency support. The larger range for rational forms over a period in \cite{Yang}
requires additional arguments at full rank.

For observability we use the $2\pi$ normalization and $D=-i\nabla$.
A subgroup $\Lambda\subset\Z^d$ is primitive if
$\Lambda=\Z^d\cap\operatorname{span}_{\R}\Lambda$.
Let $\Pi_\Lambda$ be the Fourier projection to $\Lambda$,
$H_\Lambda=\Pi_\Lambda L^2(\T_{2\pi}^d)$, and
$V_\Lambda=\Pi_\Lambda V$. This projection is averaging over the
annihilator of $\Lambda$, so it preserves real functions and contracts
all $L^s$ norms, $1\le s\le\infty$. Write
$$
 U_{G,\Lambda,b}(t)=\exp\{-it(Q_G(D)+b\cdot D+V_\Lambda)\}.
$$
\begin{theorem}\label{obs}
Let $d\ge1$, $T>0$, $0<\lambda\le L<\infty$. Fix a real
$V\in L^{4d+2}(\T_{2\pi}^d)$ and a nonnegative nonzero
$w\in L^{2d+1}([0,T]\times\T_{2\pi}^d)$. There is a constant
$c=c(d,T,\lambda,L,V,w)>0$ such that
\begin{equation}\label{observe}
 \int_0^T\int_{\T_{2\pi}^d}
 w(t,x)|U_{G,\Lambda,b}(t)f(x)|^2\,dx\,dt
 \ge c\|f\|_2^2
\end{equation}
for all real symmetric $\lambda I_d\le G\le L I_d$, all primitive
$\Lambda$, all $b\in\R^d$ and all $f\in H_\Lambda$.
\end{theorem}
For a full-rank real matrix $A$, the change of variables $x=Ay$
on $\R^d/(2\pi A\Z^d)$ gives $G=A^{-1}A^{-T}$. Taking
$\Lambda=\Z^d$, $b=0$ and $w$ the indicator of a set of positive
measure gives observability for any such flat torus. For bounded
real potentials and open cylinders this gives the estimate requested
in \cite{BBZ}. The constant may depend on the entire observation
set and on the chosen time-independent potential.

\subsection{Organization}
Section~\ref{marked} formulates a rank recursion for waves with a
quadratic error and derives Theorem~\ref{strich} from it.
Section~\ref{flow} gives the heat flow estimates, proves the full-rank
bound and reduces the other ranks to a family of weighted convolution
estimates. Starting in Section~\ref{windows}, we localize in frequency,
control thin slabs, and in Section~\ref{lifting} increase the rank
while retaining the separation and error bounds. The proof of
Theorem~\ref{obs} starts in Section~\ref{control}. It uses averages of
translated frequency windows and an induction on resonant subgroups.

\subsection{Notation}
\begin{itemize}
\item In the proof of \eqref{free} we fix $n=d+1$, $q=p/2$ and
$1<q<n/(n-1)$. We use $r$ for the current rank and $a=q/r$.
The variable $x\in\R^n$ in the rank argument includes the original
time coordinate. The heat time $t$ there is an auxiliary variable.
\item For a periodic function with rational frequencies the integral
$\int$ denotes its probability mean over any common period box.
Convolutions with integrable kernels on $\R^n$ act on periodic extensions.
Our Fourier transform has phase $e(-x\cdot\xi)$.
\item The relation $X\lesssim Y$ means $X\le CY$ and $X\sim Y$
means two-sided comparison. In the recursion constants may depend on
$n,p$ and the previously fixed geometric parameters. They are
independent of the period, the frequency separation, the number of
terms and the scalar bound $K$ below.
\end{itemize}

\section{Waves with an error in the quadratic equation}\label{marked}
\subsection{The recursion}
The use of heat flow for transverse products goes back to
Bennett, Carbery and Tao \cite{BCT}.
We follow the rank formulation of \cite[Definitions~6.2--6.5]{Yang},
adding two parameters for the minimum separation and the error.
A wave $F$ is a finite vector of scalar sums $\sum_z a_z e(z\cdot x)$
with $z\in\Q^n$. Within each scalar component the frequencies are
distinct. Its mass $m(F)$ is the sum of the squares of the coefficient
moduli over all components. We assume the following bound with the
same $K\ge1$ for every scalar component and every choice of coefficients
on its frequency set,
\begin{equation}\label{scalar}
 \int\left|\sum_z a_z e(z\cdot x)\right|^p
 \le K\left(\sum_z |a_z|^2\right)^q .
\end{equation}
By the triangle inequality in $L^q$, $\int |F|^p\le K m(F)^q$.
The scalar bound passes to subsets, translations of individual
component spectra by rational vectors and common rational invertible
linear changes of frequency. For the last assertion, clearing
denominators reduces the change to a surjective endomorphism of a
torus, which preserves Haar probability. Such a common change also
preserves mixed means of the norms of several waves.

We allow Hilbert space coefficients within a component when the
frequencies are finite. Their span is finite-dimensional, so expansion
in an orthonormal basis realizes the same norm and mass by a finite
wave satisfying \eqref{scalar}. In particular this applies to averages
of squared moduli over translations. We perform the expansion within
each original component, retaining the label of each frequency in
every copy. Equal frequencies in different components may have
different labels.

Let $1\le r\le n$. Write $W=\operatorname{span}(e_1,\ldots,e_r)$,
$V=W^\perp$ for the coordinate splitting of $\R^n$ in the rank
argument. Fix $0<\rho,\eps\le1$. Consider $r$ waves $F_i$ of mass one
with a common rational symmetric matrix $B=B_W\oplus B_V$, rational
$0<C_i\le1$ and a common $0<s\le\rho$. Each term carries labels
$g\in\Q^n$ and $w\in\R$. We require
$$
 \|B_W\|\le\rho,\quad \tfrac12 I_V\le B_V\le2 I_V,\quad
 |g|\le\rho,\quad |w|\le\eps s^2.
$$
For each ordered pair of distinct terms in the same scalar component
of $F_i$, write $\Delta z=z'-z$ and likewise for the labels. Require
\begin{equation}\label{defect}
 \begin{aligned}
 s\le|\Delta z|\le\rho,\quad &\Delta g=B\Delta z,\\
 (e_i+2C_i g)\cdot\Delta z+C_i\Delta z^T B\Delta z&=C_i\Delta w.
 \end{aligned}
\end{equation}
Singletons satisfy the pair conditions vacuously.
Define $M_r(\rho,\eps;K)$ to be the supremum of
$\int\prod_{i=1}^r |F_i|^{p/r}$ over such systems, including all
choices of $s$. H\"older's inequality gives $M_r\le K$.

\begin{proposition}\label{recur}
There exist $\rho_r,\eps_r>0$, depending only on $n,p$, such that,
with $M_r=M_r(\rho_r,\eps_r;K)$, for each $\tau>0$,
\begin{equation}\label{recursion}
 M_n\le C_\tau+\tau K,\quad
 M_r\le C_\tau+\tau K+C_\tau M_{r+1}\quad (1\le r<n).
\end{equation}
The constants $C_\tau$ are independent of $K$.
\end{proposition}

The parameters in \eqref{recursion} are fixed in descending order
of the rank before any choice of $\tau$. This distinction matters
when we return to the original time interval.

\subsection{Rounding the time frequencies}
\begin{proof}[Proof of Theorem~\ref{strich} assuming Proposition~\ref{recur}]
First allow all rational $G\ge(\lambda/2) I_d$.
Choose an integer $L\ge1$ with $1/(2L)\le\eps_1\lambda/4$.
For each $k\in\Z^d$ let $m_k$ be a nearest integer to $LQ_G(k)$.
Let $K_N$ be the supremum, over these matrices and unit $\ell^2$
sequences supported on at most $N$ frequencies, of
$$
 \frac1L\int_0^L\int_{\T_1^d}
 \left|\sum_k a_k e(k\cdot x-tm_k/L)\right|^p\,dx\,dt .
$$
It lies between one and $N^{p/2}$ and supplies \eqref{scalar}.

Choose a rational invertible $T$ with
$\tfrac12 I_d\le G_0=T^{-T}GT^{-1}\le2I_d$
by approximating the positive square root of $G$. Then
$|Tk|\ge\sqrt\lambda |k|/2$. For any fixed example above, take a
sufficiently large integer $A$ and define the rank-one system
\begin{align*}
 z_k&=(-m_k/(LA^2),Tk/A),&
 g_k&=(0,G_0Tk/A),\\
 B&=\diag(0,G_0),\quad C_1=1,&
 w_k&=(Q_G(k)-m_k/L)/A^2,\quad s=\sqrt\lambda/(2A).
\end{align*}
We have $\Delta g=B\Delta z$ and
$\Delta z_1+(g_k+g_{k'})\cdot\Delta z=\Delta w$.
The labels satisfy $|w_k|\le\eps_1s^2$. Separation is at least $s$,
and the upper bounds follow by increasing $A$. The frequency change
preserves the probability mean. Thus $K_N\le M_1(\rho_1,\eps_1;K_N)$.
Iterate \eqref{recursion} from rank one up, choosing each $\tau$
so that its product with all preceding coefficients is at most
$1/(2n)$. This yields $K_N\le C+K_N/2$, uniformly in $N$.

For $0\le t\le1$ expand
$$
 e(-tQ_G(k))=e(-tm_k/L)\sum_{j\ge0}
 \frac{(-2\pi it)^j}{j!}\left(Q_G(k)-m_k/L\right)^j .
$$
The triangle inequality costs at most $L^{1/p}\exp(\pi/L)$ times
the bound for the rounded wave in probability norm. Here $L$ is
fixed independently of $G$ and $N$. Approximate any real
$G\ge\lambda I_d$ by the rational forms just treated and pass to the
limit for finite sums. Translation of a unit time interval changes
only the phases of the coefficients. A finite covering of $I$ and
density give \eqref{free}, with the limit identified by unitarity.
\end{proof}

\section{Heat evolution with a bounded error}\label{flow}
\subsection{Modulation of the error labels}
Take a system of rank $r$ with $\rho=\rho_r$ and $\eps=\eps_r$.
Fix $\kappa>0$ small and take $\rho/\kappa\le1/2$.
As in \cite[Section~6.2]{Yang}, introduce copies indexed by all
finite words $J$ in the letters $1,\ldots,n$, including the empty
word. Also use a continuous variable $v\in\R$ with probability
density $\beta(v)=c(1+v^2)^{-2}$. For every term with labels $(g,w)$,
replace its coefficient by the vector with entries
$$
 a_z e\left(v\frac{w}{\eps s^2}\right)
 \prod_{\ell\in J}(g_\ell/\kappa)
$$
in the space with squared norm given by summation in $J$ and
integration in $\beta(v)\,dv$. Denote the resulting wave by $U_i$
and let $u_i=|U_i|^2$. The squared coefficient norm is
$|a_z|^2/(1-|g|^2/\kappa^2)$, so $1\le m(U_i)\le2$.
We retain this representation for estimates involving translations
of $v$. The finite-dimensional reduction above applies whenever
we use the scalar bound or pass to a new rank.

For any finite exponential sum $P$ on $\R$ with frequencies in $[-1,1]$,
\begin{equation}\label{mod}
 \begin{aligned}
 |P(0)|^2+\int |P'(v)|^2\beta(v)\,dv
 &\lesssim\int |P(v)|^2\beta(v)\,dv,\\
 \int |P(v+h)|^2\beta(v)\,dv
 &\lesssim(1+|h|)^4\int |P(v)|^2\beta(v)\,dv .
 \end{aligned}
\end{equation}
The second bound follows by comparing the weights. Choose a Schwartz
function $\psi$ with $\widehat\psi=1$ on $[-1,1]$. Use $P=\psi*P$
and Cauchy--Schwarz for evaluation at zero. For $P'$ use $\psi'*P$,
Minkowski's inequality and the translation bound.
In particular $|F_i|^2\lesssim u_i$ by using the empty word at zero.

Rewriting \eqref{defect} gives
$\Delta z_i=-C_i(g+g')\cdot\Delta z+C_i\Delta w$. Consequently
\begin{equation}\label{div}
 \partial_i u_i=\kappa\sum_{\ell=1}^n\partial_\ell H_{i\ell}
    +C_i\eps s^2 J_i,\quad |H_{i\ell}|\le2u_i,\quad |J_i|\lesssim u_i .
\end{equation}
Here $H_{i\ell}$ is $-2C_i$ times the real part of the sum of inner
products of the copy for each word with the copy obtained by
prefixing $\ell$, integrated against $\beta$. The two orders in
the real part supply $g_\ell$ and $g'_\ell$ after multiplication by
$\kappa$. The quantity $J_i$ is the $\beta$ average of the $v$
derivative of the sum of squared moduli of the word copies.
Differentiating their phases supplies $2\pi i\Delta w/(\eps s^2)$.
The bounds follow from Cauchy--Schwarz and \eqref{mod}. The finite
physical spectrum and geometric summability in the word length
justify these computations. The identities hold after any scalar
window is applied to the original coefficients, identically across
their copies.

\subsection{A stopping time fixed by the separation}
Write $P_t=e^{t\Delta}$ and
$f_i=P_tu_i$, $h_{i\ell}=P_tH_{i\ell}$, $j_i=P_tJ_i$.
Identity \eqref{div} and both bounds remain true for these heat
evolutions. Each $f_i$ is positive for $t>0$. Set
$$
 \Phi=\prod_{i=1}^r f_i^a,\quad S=\sum_i f_i,\quad
 D^2=t\sum_i|\nabla\log f_i|^2,\quad
 \mathcal E=\int_0^\infty\int\Phi D^2\,dx\,\frac{dt}{t}.
$$
In this section $D$ is a scalar. We have $\sup_t\int S^q\lesssim K$
by \eqref{scalar} and contraction. For $0<\gamma<1$ and $t_0\ge0$,
\begin{equation}\label{variation}
 \int_{t_0}^\infty\int S^q(f_i/S)^\gamma
 |\nabla\log f_i|^2\,dx\,dt\lesssim_\gamma \int S(t_0)^q .
\end{equation}
Indeed use the convex function $C Z^q-X^\gamma Z^{q-\gamma}$
on $0<X\le Z$ with $X=f_i$, $Z=S$. Its $XX$ derivative is
$\gamma(1-\gamma)X^{\gamma-2}Z^{q-\gamma}$. The square of the
mixed derivative divided by this quantity is $O_\gamma(Z^{q-2})$,
so a large $C$ allows us to retain half the $XX$ term as a lower
bound for the Hessian quadratic form in the $X$ direction.
Integrating the heat equation for this function of $X,Z$ gives
\eqref{variation}, by starting at a positive time and taking limits
if $t_0=0$. Taking $\gamma<\min(a,1)$ shows $\mathcal E<\infty$.

Fix $0<\theta<1$ and stop at $t_*=\theta s^{-2}$. For each
scalar component, separation gives
$$
 \sup_z\sum_{z'}\exp(-4\pi^2t_*|z-z'|^2)
 \lesssim_n \sum_{k\ge0}(k+2)^n e^{-4\pi^2\theta k^2}
 \lesssim_\theta 1
$$
by packing balls of radius $s/2$. Schur's test on the quadratic form
for its heated squared modulus, followed by summation over components,
gives $\|S(t_*)\|_\infty\lesssim_\theta1$. The tail of $\mathcal E$
after $t_*$ is therefore $O_\theta(1)$ by \eqref{variation}.

Following \cite[Section~6.2]{Yang}, consider the modified product
$$
 \Theta=\Phi\left(1-\eta\sum_{i,\ell}(h_{i\ell}/f_i)^2\right),
 \quad \Phi/2\le\Theta\le\Phi ,
$$
where $\eta>0$ is sufficiently small. In spatial direction $j$,
write $X_i=\partial_j\log f_i$ and
$Y_{i\ell}=(\partial_j h_{i\ell})/f_i$.
The Hessian of $\Theta$ applied to that direction in the variables
$(f_i,h_{i\ell})$, divided by $\Phi$, is bounded above by
$$
 a^2\left(\sum_i X_i\right)^2-a\sum_i X_i^2
 -\eta\sum_{i,\ell}Y_{i\ell}^2+C\eta\sum_i X_i^2 .
$$
Indeed the unmodified product gives the first two terms. For the
correction the pure $Y$ term has coefficient $-2\eta$, and all
mixed terms are bounded by $C\eta|X||Y|$ since $|h_{i\ell}|\le2f_i$.

Since $(r-1)a<1$, omitting any one index $i_0$ in the first sum
and applying Cauchy--Schwarz gives an upper bound
$-c\sum_i X_i^2+C X_{i_0}^2$ for the first two terms.
For $j\le r$ omit $i_0=j$ and use \eqref{div} to get
$$
 X_j^2\lesssim \kappa^2\sum_\ell|\nabla h_{j\ell}|^2/f_j^2
              +\eps^2s^4 .
$$
Choose $\eta$ small and then $\kappa$ sufficiently small to absorb
the gradient terms after summing over all directions. In this step
we retain the entire negative term
$-\eta\sum_{i,\ell}|\nabla h_{i\ell}|^2/f_i^2$ until the absorption,
including derivatives in $V$. For $j>r$,
if any $|X_{i_0}|<c_1D/\sqrt t$, we incur an error at most
$Cc_1^2D^2/t$ besides the negative term. Choose $c_1$ small enough
to absorb this error for all such directions. The remaining directions
are the coordinate vectors $v$ of $V$ for which the point lies in
$$
 \mathcal B_v=\{(x,t):\sqrt t|\partial_v\log f_i(x,t)|\ge c_1D(x,t)
                      \text{ for all }i\}.
$$
There the contribution is at most $CD^2/t$.
The heat operator $\partial_t-\Delta$ applied to $\Theta$ gives
the negative sum of the Hessian terms. Integrate up to $t_*$ and
use $\eps^2s^4\int_0^{t_*}\int\Phi\lesssim\theta K$
together with the terminal and tail estimates to obtain
\begin{equation}\label{energy}
 \int\Phi(0)+c_2\mathcal E
 \le C_\theta+C\theta K+
 C\sum_{v}\int_{\mathcal B_v}\Phi D^2\,dx\,\frac{dt}{t}.
\end{equation}
For the initial limit one may first bound $\Theta$ below by $\Phi/2$
at a positive starting time and use continuity of $\Phi$ at zero.
At rank $n$ the sum is empty. Taking $\theta$ small and recalling
$|F_i|^2\lesssim u_i$ proves the first inequality of \eqref{recursion}.

\subsection{Detection in the remaining directions}
We record the heat flow argument of
\cite[Proposition~6.11]{Yang} in the range used here. Its proof
needs only the nonnegative initial fields, the fixed exponent $a>0$
and finiteness of $\mathcal E$. In particular its constants are
independent of the label tolerances. For $M$ on $\R^n$ set
$M_t(y)=t^{-n/2}M(y/\sqrt t)$.

\begin{lemma}\label{detlemma}
Fix a coordinate vector $v$ of $V$ and $\zeta>0$.
Outside a subset of $\mathcal B_v$ of $\Phi D^2\,dx\,dt/t$ measure
at most $\zeta\mathcal E$, at points where $D>0$ one has
\begin{equation}\label{detect}
 \begin{aligned}
 f_i(2^kt,x)&\lesssim 2^{Lk} f_i(t,x)
       &&(k\ge1,\ 1\le i\le r),\\
 |M_t*u_i(x)|&\gtrsim f_i(t,x)D(t,x)
       &&\text{for some }i,M.
 \end{aligned}
\end{equation}
Here $L$ is fixed, and $M$ belongs to a fixed finite list of Schwartz
functions with Fourier transforms supported in
$\{|\xi|\le C,\ |\xi\cdot v|\ge c\}$. The constants may depend on
$\zeta,n,p,c_1$.
\end{lemma}
\begin{proof}
Let $e_0=\Phi D^2/t$ and, with $u\in[0,1]$ for the last $r$ components,
write
$$
 \mathcal G(t,x)=\sqrt\Phi\left(1,(e^{iu\log f_i})_{i=1}^r\right)
 \in\C\oplus L^2([0,1],\C^r).
$$
Then $|\nabla\mathcal G|^2\lesssim e_0$ and
$|(\partial_t-\Delta)\Phi|\lesssim e_0$. We first show that
\begin{equation}\label{timeinc}
 \|\mathcal G(2t)-\mathcal G(t)\|_2^2
 \lesssim t\int e_0(t)+\int_{t/2}^{4t}\int e_0(s)\,dx\,ds .
\end{equation}
By Duhamel's formula,
$\|\Phi(4t)-P_{3t}\Phi(t)\|_1\lesssim\int_t^{4t}\int e_0$.
Taking square roots bounds the squared $L^2$ distance by the same
quantity. Moreover
$$
 \|\sqrt{P_{3t}\Phi(t)}-\sqrt{\Phi(t)}\|_2^2
 \lesssim t\int e_0(t)
$$
by the reverse triangle inequality in the probability measure
of the heat kernel and the $L^2$ translation estimate for
$\sqrt{\Phi(t)}$. These bounds give \eqref{timeinc} on the set
$\Phi(4t)>4\Phi(t)$ since $f_i(2t)\le2^{n/2}f_i(4t)$.

On the complement, $f_i(4t,x)\sim f_i(t,x)$ for every $i$ by the
Gaussian lower comparisons for all other factors. Throughout
$B(x,\sqrt t)\times[3t/4,2t]$ we have $f_i\sim f_i(t,x)$.
For the upper bound compare the kernel to the one at $(4t,x)$.
For the lower bound, the part of the integral for $f_i(t,x)$
outside a fixed large multiple of $B(x,\sqrt t)$ is at most
$f_i(t,x)/2$ by comparison with the kernel at $(4t,x)$.
On the remaining ball compare the Gaussians directly.
The interior gradient estimate for the heat equation applied to
each spatial derivative of $f_i$ now gives
$$
 \sup_{t\le s\le2t}|\partial_s f_i(s,x)|^2
 \lesssim t^{-1}\operatorname{avg}_{B(x,\sqrt t)\times[3t/4,2t]}
                       |\nabla f_i|^2 .
$$
Indeed one can first rescale to $t=1$, apply the interior $L^2$
to supremum derivative estimate and use $\partial_s f_i=\Delta f_i$.
Multiply by $t^2\Phi(t,x)/f_i(t,x)^2$ and integrate in $x$.
The local comparisons and Fubini give the required bound for the
increments of $\mathcal G$.

For $|y|\le R$, $R\ge1$, and $s=t,t/2$, it follows that
\begin{equation}\label{translate}
 \int_0^\infty\int
 |\mathcal G(s,x+\sqrt t\,y)-\mathcal G(t,x)|^2\,dx\,\frac{dt}{t}
 \lesssim\log^2(2R)\mathcal E.
\end{equation}
In fact the time increment in \eqref{timeinc} costs $O(\mathcal E)$
in this squared norm after integration in $dt/t$. Ascend by
doublings to heat time comparable to $R^2t$, translate there using
the gradient bound, and descend. The triangle inequality gives
\eqref{translate}. The same argument without translation gives
$O(k^2\mathcal E)$ for $s=2^kt$, $k\ge1$.

At points where $D>0$ we can now require that the averages of the
squared increments in \eqref{translate} over $|y|\le R$ and over
the line segment $y=uv$, $|u|\le R$, be bounded by
$C_\zeta\Phi D^2\log^4(2R)$ for both $s=t,t/2$ and every dyadic
$R\ge1$. The discarded energy is at most $\zeta\mathcal E/2$ by
Chebyshev's inequality and summation over dyadic $R$.

We can also impose the first bound of \eqref{detect}. Write
$\Lambda_k=\Phi(2^kt,x)/\Phi(t,x)$. If a growth bound fails then
$\Lambda_k\ge A2^k$, with $A$ arbitrarily large, by choosing $L$
and the constant in the growth bound sufficiently large.
Here every factor has ratio at least $2^{-kn/2}$ before raising
to $a$. Gaussian differentiation and Jensen's inequality give
$$
 t|\nabla\log f_i(t,x)|^2\le
 2\log\left(2^{n/2} f_i(2t,x)/f_i(t,x)\right).
$$
Indeed the left hand side is the squared mean of
$(y-x)/(2\sqrt t)$ in the normalized convolution for $f_i(t,x)$.
The exponential of half the squared length has expectation equal
to the argument of the logarithm. Comparing $2t$ with $2^kt$ and
summing gives $D^2\lesssim k+\log\Lambda_k\lesssim\sqrt{\Lambda_k}$
on this exceptional set. Thus there
$$
 \Phi D^2\lesssim(A2^k)^{-1/2}
 |\sqrt{\Phi(2^kt,x)}-\sqrt{\Phi(t,x)}|^2 .
$$
Summing the time increment bounds costs at most
$C A^{-1/2}\mathcal E$, as required. The retained points have
$D\lesssim1$.

Suppose now that no finite list detects all retained points in
$\mathcal B_v$ with $D>0$. Take a countable dense family of smooth
compactly supported Fourier tests away from $\{\xi\cdot v=0\}$,
using a compact exhaustion there. For each test include the kernel
obtained by applying a half unit of heat flow to its reflected
inverse Fourier transform. By taking successively longer finite
lists we find a sequence of systems and retained points such that
all fixed test outputs divided by $f_i(t,x)D$ tend to zero.
Consider the functions
$$
 H_i(y)=\frac{f_i(t/2,x+\sqrt t\,y)/f_i(t,x)-1}{D}.
$$
The ratio before subtraction is bounded on a ball of radius $R\ge1$
by $C(1+R)^{C'}$ by the growth bound and comparison at a dyadic heat
time comparable to $R^2t$. For any ratio $z>0$ we have
$|z-1|\lesssim(1+z)\min(1,|\log z|)$. Also
$\int_0^1|e^{iu\log z}-1|^2\,du\gtrsim\min(1,|\log z|^2)$.
Using the first component of $\mathcal G$ to control the change in
$\sqrt{\Phi}$, the other components therefore bound
$\min(1,|\log z|)$ by a constant times the increment norm divided
by $\sqrt{\Phi(t,x)}$. For each spatial test $\varphi$ in the family,
$M=P_{1/2}[\varphi(-\,\cdot)]$ satisfies
$$
 \int_{\R^n} H_i(y)\varphi(y)\,dy
 =\frac{(M_t*u_i)(x)}{f_i(t,x)D(t,x)},
$$
since $\varphi$ has integral zero. The ball estimates give uniform local $L^2$
bounds for $H_i$ with polynomial growth in $R$.

Pass to a subsequence converging weakly in local $L^2$ and in
tempered distributions. By the choice of the tests the limit has
Fourier support in $\{\xi\cdot v=0\}$. After a half unit of heat
flow the convergence is smooth on compact sets, by the polynomial
bounds and Gaussian decay. Denote the resulting smooth limit by $L_i$.
Each $L_i$ restricts to a polynomial on the line in direction $v$,
since a sufficiently large power of $\xi\cdot v$ annihilates the
Fourier distribution. We have $L_i(0)=0$ and
$|\partial_v L_i(0)|\ge c_1$ by membership in $\mathcal B_v$.
Pass further so $D\to D_0\ge0$. If $D_0=0$, the line estimates at
$s=t$ and the logarithmic comparison give
$\operatorname{avg}_{|u|\le R}|L_i(uv)|^2\lesssim\log^4(2R)$
by passage to the limit for each fixed dyadic $R$. Indeed the
heated ratios converge uniformly to one on that segment and eventually
lie in $[1/2,2]$, so the logarithmic comparison costs a constant
independent of $R$. This contradicts
the derivative bound. If $D_0>0$, every $1+D_0L_i(uv)$ is a
nonnegative nonconstant polynomial. The squared increment of the
first component, divided by $\Phi(t,x)$, tends to
$$
 \left(\prod_i(1+D_0L_i(uv))^{a/2}-1\right)^2 .
$$
Its average grows at least as a positive power of $R$, again a
contradiction. This proves detection.
\end{proof}

\subsection{Reduction to a weighted convolution bound}
Choose $\zeta$ sufficiently small in Lemma~\ref{detlemma} so that
the exceptional contribution in \eqref{energy} can be absorbed into
$c_2\mathcal E$. Fix $0<\nu<1/r$. If some $f_l<\nu S$, then,
for every $i$ and $0<\gamma<\min(a,1)$,
$$
 \Phi\le\nu^{a-\gamma} S^q(f_i/S)^\gamma .
$$
This follows by writing $\Phi/S^q$ as a product of the powers
$(f_k/S)^a$ and holds also when $l=i$. By \eqref{variation} the
energy of these points is $O_\gamma(\nu^{a-\gamma}K)$.
Denote by $\Omega_t$ the set of $x$ satisfying the first line of
\eqref{detect} and all $f_i\ge\nu S$. On the retained part of each
$\mathcal B_v$ use the second line of \eqref{detect}. Since
$\Phi\le S^q$, it suffices, for each $i$ and each detecting kernel
$M$, to prove the following bound for every $\tau'>0$,
\begin{equation}\label{target}
 \sum_{j\in\Z}\int_{\Omega_t} S^{q-2}|M_t*u_i|^2\,dx
 \le \tau' K+C_{\nu,\tau'}M_{r+1},
 \quad t=(u2^{-j})^{-2},\quad 1\le u<2 .
\end{equation}
Indeed one then integrates in $2\,du/u$ and sums over the finite
list. In particular the tolerances used to prove \eqref{target}
must be independent of $\nu,\theta$ and $\tau'$.
The decomposition and summation in the following sections use
Yang's argument \cite[Sections~6.5--6.8]{Yang}. We give the details
because \eqref{defect} changes the behavior of the waves under long
translations and under the linear maps that increase the rank.

\section{Frequency windows and weighted orthogonality}\label{windows}

We prove \eqref{target} for $r<n$, with the tolerances
$\rho_{r+1},\eps_{r+1}$ already fixed. Write $M_{r+1}$ for the constant at
these tolerances and the same $K$. Fix one family $i$, a detecting kernel $M$
from \eqref{detect} and $1\le u<2$. At depth $j$ let $R=u2^{-j}$ and
$t=R^{-2}$. Convolutions act on periodic extensions to $\R^n$. Integrals in
the space variable without a specified domain are probability means on a
common period box. In particular $\int_{\Omega_t}$ denotes that
mean with the indicator of $\Omega_t$ inserted. We keep the representation of $U_i$ by words and the
continuous variable $v$ until after the estimate for translations along
a slab normal.

\subsection{Pairs of windows and their masses}

We use the decomposition of Yang \cite[Sections~6.5--6.6]{Yang}.
After a finite smooth subdivision we may assume that $\widehat M$ is
supported in a ball $\mathcal D$ such that
\begin{equation}\label{wincone}
 |D|\le C,\quad |D_V|\ge c,\quad D^TBD'\ge c
 \quad(D,D'\in\mathcal D).
\end{equation}
Here $D,D'$ denote rescaled frequencies. Indeed the first two bounds follow
from detection. The ellipticity on $V$ and the small norm on $W$ give the
third bound first for $D=D'$, then throughout a small ball. The ball size
and the upper bound on $\rho_r$ can be chosen using only the detection
constants and $n$. Whenever a frequency difference $RD'$ contributes, it
joins distinct terms of one scalar component. In particular
\begin{equation}\label{winscales}
 s\le CR,\quad cR\le\rho_r .
\end{equation}
Thus there are only finitely many contributing depths for a given system.

Choose a nonnegative smooth partition of unity in the joint variables
$(z,g)$, obtained by translating a fixed compactly supported function at
mesh $\delta R$ in all $2n$ coordinates. We shall fix $\delta$ in
Section~\ref{lifting}. Write $U_h$ for the wave obtained by multiplying
each coefficient of $U_i$ by the partition function of the window $h$.
The multiplier is the same on all copies of a given term. Write $m_h$ for
the mass of the terms in its supporting cube before multiplication,
including the masses of the copies. Omit empty windows. Bounded overlap
gives $\sum_hm_h\lesssim1$ at every depth. We use inner products linear
in the first entry. In
$$
 M_t*u_i=\sum_{h,l}M_t*\langle U_h,U_l\rangle
$$
we retain only ordered pairs with a common scalar component containing
actual terms in the two windows such that
\begin{equation}\label{winwitness}
 z_h-z_l=RD',\quad g_h-g_l=RBD',\quad D'\in\mathcal D.
\end{equation}
The second identity follows from \eqref{defect}. Thus each window
participates in at most a bounded number of pairs at its depth, with a
bound allowed to depend on $\delta$. For the other families we use the
same construction of windows, without selecting pairs.

We recall the mass estimates of \cite[Lemma~6.15]{Yang} to specify
the geometric conditions needed here. Split the pairs into finitely many
colors. At each depth within a color there are groups $A$ of boundedly
many pairs, each in a common parent cube of side $L_0R$ in the joint
variables. Let $m_A$ be the entire mass in that cube, and let $g_A$ be
the label of any term in it. Assign to each group a dyadic number $w_A$
in $(0,1]$, called its layer. We distinguish this number from the term
label $w$ in \eqref{defect}. For each color and layer $\omega$ the
estimates are
\begin{equation}\label{winmass}
 \sum_{\substack{A\text{ at depth }j,\ w_A=\omega\\
                  |D\cdot g_A-\beta|\le C_*R}}m_A
 \lesssim_{C_*}\omega,\quad
 \sum_j\sum_{\substack{A\text{ at depth }j\\ w_A=\omega}}
             \sum_{(h,l)\in A}\min(m_h,m_l)\lesssim1 .
\end{equation}
The first estimate is uniform in $j$, $D\in\mathcal D$ and $\beta\in\R$.

To see this, choose large and small dyadic constants $L_0$ and $L_1$,
respectively, and then $\delta$ sufficiently small compared with $L_1$.
Use five nested dyadic grids per coordinate with lengths $u2^k$.
At a reference scale the five origins modulo a cell, in units of the
cell length, are $0,1/5,\ldots,4/5$. On refinement replace each offset by
its double modulo one, and use the inverse permutation on coarsening.
In each coordinate the interval spanning the two windows excludes at
most one grid at length $L_0R$. Each window excludes at most one grid at
length $L_1R$. Hence both lie in a common parent of side $L_0R$ and in
distinct descendants of side $L_1R$ on some joint grid. By
\eqref{wincone} and \eqref{winwitness}, the $D\cdot g$ projections of
these descendants are separated by at least $cR/2$ for every
$D\in\mathcal D$, on decreasing $L_1$ if needed. Choose one such grid
for each pair. A color specifies this grid, the residue of $j$ modulo
$\log_2(L_0/L_1)$ and the ordered positions of the two descendants
within the parent. A parent determines a group in this color, and the
bound on the number of pairs follows by counting windows in its
descendants.

Normalize the mass of the family to a probability and use the tree of
parents in one color, including any missing intermediate generations.
Start at the coarsest contributing depth with initial probabilities
given by the root masses. Each step spans $\log_2(L_0/L_1)$ dyadic
levels.
At a parent carrying a group, first reveal the union of its two specified
children or one of the other children separately. In the former case
reveal the binary choice within the union. At other parents reveal the
child directly. Let $Q$ be the product of the conditional probabilities
of just the binary choices on the path to a parent, before its own split.
Use the unique layer $\omega$ for which $\omega/2<Q\le\omega$.
A path can take the less probable binary child at most once in a given
layer, since this reduces the product by at least a factor of two.
Break ties consistently. Each minimum in \eqref{winmass} is at most the
smaller of the masses of these two children, so summing the probabilities
of these choices gives the second bound.

For the first, enlarge the indicated strip by $O(L_0R)$ so that it
contains every selected parent. At an ancestor scale $R'$ larger than
a fixed multiple of $R$, at most one of the two distinguished children
can meet the enlarged strip, by their separation at scale $R'$.
Omit the binary probabilities in computing the probabilities of the
paths to the selected parents. The sum of the remaining products does
not increase at any such ancestor. It can at most double per generation
during the bounded number of final generations. Including the original
distribution of the roots, the resulting sum is bounded. Restoring the
binary products costs at most a factor $\omega$. The total unnormalized
mass is bounded, proving \eqref{winmass}.

\subsection{Local averages and thin slabs}

For $H$ sufficiently large let $W_R(y)=R^n(1+R|y|)^{-H}$. We have
\begin{equation}\label{winlocal}
 \sum_h |U_h|^2\lesssim W_R*u_i,\quad
 W_R*u_i\lesssim f_i(t,\cdot)\quad\text{on }\Omega_t .
\end{equation}
The first bound holds everywhere. To verify it, work in one original
scalar component with all its copies, denoted by $P$. There
$g=Bz+g_*$ for a fixed $g_*$, so each frequency cube of mesh
$b_0=\delta R$ meets only boundedly many label windows. With frequency
center $b_0 k$, $k\in\Z^n$, the corresponding symbols in
$\zeta=z/b_0-k$ are supported in a fixed cube with all derivatives
bounded uniformly. Expand on a larger cube of side $L'$ and multiply
by a common smooth function $\chi$ supported in its interior and equal
to one on the smaller cube. The coefficients of the resulting terms
$\chi(\zeta)e(m\cdot\zeta/L')$ are $O_N((1+|m|)^{-N})$ for every $N$.

For $m=0$ the multiplier values, indexed by $k$, are
$$
 \int_{\R^n}\check\chi(y)P(x-y/b_0)e(k\cdot y)\,dy .
$$
Parseval after periodizing the integrand without the character, followed
by Cauchy--Schwarz in the sum over translates of the unit cube, bounds
the sum of their squared norms by
$$
 C_H\int_{\R^n}(1+|y|)^{-H}|P(x-y/b_0)|^2\,dy .
$$
Indeed the sum over integer translates of
$|\check\chi(y)|^2(1+|y|)^H$ is uniformly bounded. A general $m$
translates $x$ by $m/(L'b_0)$, up to a scalar phase. This costs at
most $C_H(1+|m|)^H$ in the squared estimate. The triangle inequality
in the square sum, rapid decay of the coefficients and summation over
the original components prove the first inequality of \eqref{winlocal},
since $W_{b_0}\lesssim_{\delta,H}W_R$. For the second, use heat
averages at times $2^{2j'}t$ on the balls of radii $2^{j'}/R$,
$j'\ge0$, and use the growth bound in \eqref{detect}. The series is
summable for $H>n+2L$ if $L$ is the growth exponent there.

For a group $A$ write $n_A=e_i+2C_i g_A$. Every frequency $\xi$ of
$\langle U_h,U_l\rangle$ for a pair in $A$ satisfies
\begin{equation}\label{winslab}
 |\xi|\lesssim R,\quad |n_A\cdot\xi|\lesssim C_iR^2 .
\end{equation}
In fact the two terms belong to the parent and to the same original
component, so $|g-g_A|\lesssim R$ and
$|\Delta w|\le2\eps_r s^2\lesssim R^2$ by \eqref{winscales}.
Now use \eqref{defect}. Take smooth compactly supported cutoffs in
$\xi/R$ and $n_A\cdot\xi/(C_iR^2)$ whose product $\Pi_A$ is one on
\eqref{winslab} and vanishes outside the doubled bounds. Let
$$
 \widehat K_A(\xi)=\widehat M(\xi/R)\Pi_A(\xi),\quad L_A=|K_A| .
$$
Then $\|L_A\|_1\lesssim1$ and for every window in $A$,
\begin{equation}\label{winlong}
 L_A*|U_h|^2\lesssim W_R*|U_h|^2 .
\end{equation}

Here the long translation in \cite[Lemma~6.17]{Yang} needs an extra
estimate for the defect. By Fourier inversion the convolution by $L_A$
on nonnegative functions is bounded by an average of translations by
$$
 y/R+\alpha n_A/(C_iR^2)
$$
with weight at most $C_N(1+|y|+|\alpha|)^{-N}$ in $dy\,d\alpha$,
for every $N$. This follows by taking the absolute values of the
inverse transforms of the isotropic and one-dimensional factors before
their convolution. In one original component of the window fix a term
$(z_0,g_0,w_0)$. With $\zeta=(z-z_0)/R$ we have
\begin{equation}\label{winphase}
 \frac{n_A\cdot(z-z_0)}{C_iR^2}
 =-2\frac{g_0-g_A}{R}\cdot\zeta-\zeta^TB\zeta+\frac{w-w_0}{R^2}.
\end{equation}
The exponential with parameter $\alpha$ of the first two terms, after
inserting a smooth cutoff equal to one on the support in $\zeta$, has an
inverse transform bounded by
$C_N(1+|\alpha|)^{C_N}(1+|y'|)^{-N}$. This follows by differentiation
on a fixed compact set. The last term can vary arbitrarily between
nearby frequencies. In the continuous modulation variable it acts,
up to a constant phase, by the translation
$$
 v\longmapsto v+\alpha\eps_r s^2/R^2 .
$$
The opposite translation sign gives the same estimate. By
\eqref{winscales} and \eqref{mod} its cost in the squared norm is
$O((1+|\alpha|)^4)$. This is why we retain the continuous representation
in this step. Apply Cauchy--Schwarz in the convolution with the smooth
part of \eqref{winphase}, using kernel decay of order greater than
$H+n$. The resulting squared estimate is bounded by a polynomial in
$1+|\alpha|$ times a convolution of $|U_h|^2$ with $W_R$, translated
by $y/R$. That translation costs a further factor $(1+|y|)^H$.
Integration against the rapidly decreasing weight proves
\eqref{winlong}, uniformly even as $C_i$ tends to zero.

\subsection{Summation over small layers}

Fix a depth, color and layer $\omega$. For the groups in this sum
define
$$
 a_A=\sum_{h\text{ in }A}|U_h|^2,\quad
 d_A=\sum_{(h,l)\in A}\langle U_h,U_l\rangle,\quad W_A=m_A/\omega .
$$
Each window occurs once in $a_A$. We have $|d_A|\lesssim a_A$ and
$K_A*d_A=M_t*d_A$. By \eqref{winlong}, the first inequality of
\eqref{winlocal} on all of space, $W_R*W_R\lesssim W_R$, and the
second inequality of \eqref{winlocal},
$$
 \sum_A L_A*a_A\lesssim S\quad\text{on }\Omega_t .
$$
For a frequency $\xi=RD$ in the support of $\widehat K_A$, the
enlarged slab requires $|D\cdot g_A+D_i/(2C_i)|\lesssim R$. Thus
\eqref{winmass} bounds the sum of $W_A$ over these groups by a
constant. Cauchy--Schwarz at each frequency and Parseval give
\begin{equation}\label{winorth}
 \int\left|\sum_A K_A*b_A\right|^2
 \lesssim\sum_A W_A^{-1}\int|b_A|^2
\end{equation}
for arbitrary square-integrable periodic $b_A$.

We use the weighted estimate of \cite[Lemma~5.2]{Yang} in the form
\begin{equation}\label{winweight}
 \int_{\Omega_t}S^{q-2}\left|\sum_A K_A*d_A\right|^2
 \lesssim \sum_A W_A^{1-q}\int a_A^{q-2}|d_A|^2 .
\end{equation}
To check the negative powers, for $v>0$ decompose
$$
 d_A=l_A+h_A,\quad l_A=\frac{vW_A d_A}{vW_A+a_A},
 \quad h_A=\frac{a_A d_A}{vW_A+a_A}.
$$
Bound the squared modulus of the sum divided by $v+S$ by the sum of
the two squared moduli divided by $v$ and $S$, respectively.
For the first term apply \eqref{winorth}. For the second use
$$
 \left|\sum_A K_A*h_A\right|^2\le
 \left(\sum_A L_A*a_A\right)
 \left(\sum_A L_A*(|h_A|^2/a_A)\right).
$$
Upon integration the total is bounded by a constant times
$$
 \sum_A\int\left(\frac{|l_A|^2}{vW_A}+\frac{|h_A|^2}{a_A}\right)
 =\sum_A\int\frac{|d_A|^2}{vW_A+a_A}.
$$
Multiply by $v^{q-2}$ and integrate in $v$. The integral
$\int_0^\infty z^{q-2}/(1+z)\,dz$ is finite since $1<q<2$.
Rescaling on the two sides gives \eqref{winweight}, with terms at
$a_A=0$ interpreted as zero.

In estimating the absolute value for an individual pair, denote its
larger mass by $m_h$ and its smaller mass by $m_l$, preserving the
original order in the inner product. We have
$$
 a_A^{q-2}|\langle U_h,U_l\rangle|^2
 \le |U_h|^{p-2}|U_l|^2 .
$$
By H\"older's inequality and \eqref{scalar}, the integral on the
right is at most $K m_h^{q-1}m_l$. Since each group contains only
boundedly many pairs and $m_h\le m_A$, its cost in \eqref{winweight}
is bounded by the sum over its pairs of $CK\omega^{q-1}m_l$.
Summing over the depths by \eqref{winmass} gives $CK\omega^{q-1}$.
Consequently the contribution of $\omega<\omega_*$ to the square
root of the left side of \eqref{target} is at most
\begin{equation}\label{winsmall}
 C K^{1/2}\omega_*^{(q-1)/2}.
\end{equation}
Here we used the triangle inequality in the weighted square norm
and summed over the finitely many colors. The exponent $(q-1)/2$
is strictly positive throughout the range under consideration.

\section{Raising the rank with a quadratic defect}\label{lifting}

Choose a pair as in \eqref{winwitness} in family $i$ and one window
in each other family. For each of the $r+1$ selected windows divide
its wave by the square root of its mass before the partition. We may
independently translate these normalized waves or replace their squared
norms by probability averages of translates of their squared norms.
Write $V_l$ for the resulting waves, with the pair indexed by $i,r+1$.
Averages can be represented by vector components, using a Gram matrix
separately within each original scalar component. In particular they
preserve the frequency labels. Averages of fixed finite mass are also
allowed with a corresponding factor in the bound. We show that
\begin{equation}\label{winraise}
 \int\prod_{l=1}^{r+1}|V_l|^b\lesssim M_{r+1},
 \quad b=\frac{p}{r+1} .
\end{equation}
The implicit constant may depend on the fixed geometry and on $\delta$.
The argument follows \cite[Lemma~6.19]{Yang}. We track the width of
the two principal windows and the new separation scale explicitly.

\subsection{A narrow coordinate in two windows}

Choose rational $R_0$ with $R<R_0<2R$. We can assume $R_0\le1$ by
\eqref{winscales} and the choice of $\rho_r$. Use as reference terms
of the pair the actual terms in \eqref{winwitness}, writing
$$
 z_{r+1}-z_i=R_0d_0,\quad
 g_{r+1}-g_i=R_0Bd_0,\quad |d_0|\lesssim1,\quad |(d_0)_V|\gtrsim1.
$$
Choose any term of each remaining window as reference. Within
window $l$ write
$$
 y=(z-z_l)/R_0,\quad t'=(g-g_l)/R_0 .
$$
We have $|y|+|t'|\lesssim\delta$ throughout the window even for
components that do not contain its reference term. All difference
identities below are taken within a component. The passage from $z$
to $y$ preserves the mixed mean, by rational dilation common to all
windows and separate translations of their frequencies.

For $l\le r$ let $n_l=e_l+2C_l g_l$. Let $N_0$ have first $r$ rows
$n_l^T$ and the remaining coordinate rows. Define
$$
 U=N_0^{-1}\operatorname{diag}(1,\ldots,1,C_i R_0,1,\ldots,1),
 \quad Y=U^{-1}y ,
$$
where the exceptional entry is at $i$. The norm of $U$ is bounded
since $N_0$ differs from the identity by $O(\rho_r)$. The only
coordinate of $Y$ that can become large is $n_i\cdot y/(C_iR_0)$.
For either principal window, \eqref{defect} gives
\begin{equation}\label{winwidth}
 \frac{n_i\cdot\Delta y}{C_i R_0}
 =-2t'\cdot\Delta y-\Delta y^T B\Delta y
   -2{\bf1}_{\{l=r+1\}}Bd_0\cdot\Delta y
   +\frac{\Delta w}{R_0^2}.
\end{equation}
Here $t'$ belongs to the first term of the difference. Since $s\lesssim R_0$
and $|\Delta w|\le2\eps_r s^2$, the two coordinate widths within each
component are $O(\delta^2+\eps_r)$ and $O(\delta+\eps_r)$,
respectively. We require $\eps_r\le\delta$.

\subsection{Splitting the remaining windows}

We work in the physical variable dual to $y$. Average the mixed mean
over simultaneous translations by $v n_i/(C_iR_0)$, $0\le v\le1$.
Translation invariance makes this an equality. For a scalar component
of a principal window the resulting frequencies in $v$ have diameter
$O(\delta)$ by \eqref{winwidth}. Remove a common phase in each
component to center these frequencies. If $P(v)$ is the resulting
vector, the supremum of its squared norm is bounded by
$$
 C\int_0^1 (|P(v)|^2+|P'(v)|^2)\,dv .
$$
This is the squared norm of another vector wave, up to the fixed
constant. Indeed the coefficient at each $y$ is now a vector of its
translated coefficients and their $v$ derivatives. The mass is bounded
since the centered frequencies are $O(\delta)$. This procedure uses
only the old frequencies and the old labels.

For each remaining window first use H\"older's inequality in $v$,
after taking the two principal suprema. Since $(r-1)b\le2$, it
suffices to bound separately the mean square of each of these
$r-1$ waves. Partition the frequencies in each scalar component into
slots according to the intervals $[k\delta,(k+1)\delta)$ containing
$n_i\cdot y/(C_iR_0)$. Majorize the indicator of $[0,1]$ by a
nonnegative integrable function with Fourier support in
$(-\delta/2,\delta/2)$ and integral $O_\delta(1)$. A constant times a
squared sinc function centered at $1/2$ with sufficiently small
bandwidth has these properties. In this weighted integral, slots
with indices differing by at least two are orthogonal. By
Cauchy--Schwarz the whole mean square is bounded by three times the
sum of the weighted slot mean squares. Represent each slot mean
square separately by the Gram construction. The sum of the masses
is $O_\delta(1)$, since the slots partition the terms.

Thus the integral in \eqref{winraise} is bounded by a constant times
a mixed mean of $r+1$ waves with bounded masses. For $r=1$ only the
two principal estimates are needed. Every new component has diameter
$O(\delta)$ in $Y$ coordinates. We may translate the frequencies of
each component there by one of its frequencies to center it, leaving
$t'$ and $w$ unchanged. These operations preserve \eqref{scalar}
since each new scalar frequency set is contained in a rational
invertible affine image of an original one.

\subsection{The new labels, tolerances and separation}

Set $B_0=U^TBU$, $t''=U^T t'$ and let $H$ have rows $H_l^T$ with
$$
 H_l=e_l\quad (l\le r),\quad H_{r+1}=e_i+2U^TBd_0 .
$$
Take $C'_i=C'_{r+1}=1$ and $C'_l=C_lR_0$ for all other windows.
These are positive rationals at most one. Substituting $\Delta y=U\Delta Y$
in \eqref{defect} gives $\Delta t''=B_0\Delta Y$ and
\begin{equation}\label{wintrans}
 (H_l+2C'_l t'')\cdot\Delta Y+C'_l\Delta Y^TB_0\Delta Y
 =C'_l\Delta w/R_0^2 .
\end{equation}
Indeed division by $R_0$ gives a right side $C_l\Delta w/R_0$ in
the original family $l$. For the two principal windows we additionally
divide by $C_i R_0$, as in \eqref{winwidth}.

For $v\in V$ we have $(Uv)_V=v$ and $|(Uv)_W|\lesssim\rho_r|v|$.
In particular
$$
 d_0^TBU(0,(d_0)_V)
 =(d_0)_V^TB_V(d_0)_V+O(\rho_r^2)\gtrsim1 .
$$
Hence the restriction of the last row of $H$ to $V$ has norm bounded
below, and $H$ has a uniformly bounded right inverse. Also
$\ker H\subset V$, on which $B_0$ is uniformly positive definite.
The bounds hold independently of $C_iR_0$.

Choose a rational matrix $E$ whose columns span $\ker H$ and satisfy
$\frac12 I\le E^TB_0 E\le2I$. One can approximate a real orthonormal
basis for this form in rational coordinates of the kernel.
Choose a bounded rational right inverse $J_0$ of $H$ using a minor
bounded away from zero, and set
$$
 J=J_0-E(E^TB_0 E)^{-1}E^TB_0J_0 .
$$
Thus $HJ=I$ and $E^TB_0J=0$. If the kernel is zero we omit $E$
and take $J=J_0$. For a sufficiently small positive rational $\sigma$,
define
\begin{equation}\label{winlift}
 \begin{aligned}
 \Gamma&=[\sigma J,E],& Y&=\sigma\Gamma Z,\\
 g_{\rm new}&=\sigma^{-1}\Gamma^Tt'',&
 B_{\rm new}&=\Gamma^T B_0\Gamma,\quad
 w_{\rm new}=\frac{w}{R_0^2\sigma^2}.
 \end{aligned}
\end{equation}
The norm of $\Gamma$ is bounded and $\|\Gamma^{-1}\|\lesssim1/\sigma$.
For the inverse bound, $H$ recovers $\sigma$ times the first $r+1$
coordinates. After subtraction of their lift by $J$, the remaining
coordinates are recovered using the lower bound on $E^TB_0E$.
In particular the change of frequencies is rational and invertible.

Since $H\Gamma=[\sigma I,0]$, division of \eqref{wintrans} by
$\sigma^2$ gives \eqref{defect} with the first $r+1$ coordinate
normals and the labels in \eqref{winlift}. We have
$\Delta g_{\rm new}=B_{\rm new}\Delta Z$. The new form is block
diagonal with first block of norm $O(\sigma^2)$ and second block
$E^TB_0E$. Moreover
$$
 |g_{\rm new}|\lesssim\delta/\sigma,\quad
 |\Delta Z|\lesssim\delta/\sigma^2 .
$$
First choose $\sigma$ small for the next tolerance $\rho_{r+1}$,
then $\delta$ small enough for both bounds and the grid construction.

The original separation also gives a lower bound. In each component
$\Delta z=R_0U\sigma\Gamma\Delta Z$, whence
$|\Delta Z|\ge s/(C R_0\sigma)$ for distinct terms. Since
$s/R_0\le C_0$ with a uniform $C_0$, choose
$0<\beta\le\min\{1/(C\sigma),\rho_{r+1}/C_0\}$ and use
$$
 s'=\beta s/R_0\le\rho_{r+1},\quad
 \eps_r\le\min(\delta,\eps_{r+1}\sigma^2\beta^2).
$$
Then $|\Delta Z|\ge s'$ and
$|w_{\rm new}|\le\eps_{r+1}(s')^2$ simultaneously for all components.
No inverse power of a vanishing $C_i$ occurs in these bounds. The
choices may be made uniformly over the finite detection list. This
proves admissibility at rank $r+1$. Normalize by the actual masses
and use homogeneity to restore them, omitting a zero product if a
wave vanishes. This proves \eqref{winraise}.

\section{Summation of the retained pairs}\label{winretained}

\subsection{Truncating the two principal windows}

We finish \eqref{target} by the two truncations in
\cite[Section~6.8]{Yang}. At each depth let $\mathcal P_j$ consist
of the pairs in layers $\omega\ge\omega_*$. Each pair is assigned
to a single group $A=A(h,l)$, and we label its windows so that
$m_h\ge m_l$. In the formulas below the inner product always has
its original order, with complex conjugation if the mass ordering
reverses the pair. Write
$$
 a_j=\sum_{(h,l)\in\mathcal P_j}m_l,\quad c_{hl}=\sqrt{m_hm_l},
 \quad V_h=|U_h|/\sqrt{m_h} .
$$
Here $V_h$ denotes a nonnegative normalized window norm. By
\eqref{winmass}, bounded multiplicity and Cauchy--Schwarz,
\begin{equation}\label{winsum}
 \sum_j a_j\lesssim_{\omega_*}1,\quad
 \sum_{(h,l)\in\mathcal P_j}c_{hl}\lesssim\sqrt{a_j}.
\end{equation}
Indeed at a fixed depth the sum of the larger masses is bounded,
and there are only finitely many retained layers.

Let $T_j$ be the sum of $K_A*\langle U_h,U_l\rangle$ over these pairs.
Keep in each integral only those $y$ for which
\begin{equation}\label{wincut}
 V_h(x-y),\ V_l(x-y)\le H_0\sqrt{S(t,x)}
\end{equation}
and call the result $T_j^0(x)$. Denote the allowed set of $(x,y)$
by $G_{hl}$. By Cauchy--Schwarz in the pairs and the integration
variable, on $\Omega_t$,
\begin{align*}
 |T_j-T_j^0|^2
 &\le\left(\sum_{(h,l)\in\mathcal P_j} L_A*|U_h|^2\right)
 \sum_{(h,l)\in\mathcal P_j}m_l\int L_A(y)V_l(x-y)^2
                  {\bf1}_{G_{hl}^c}(x,y)\,dy\\
 &\lesssim S(t,x)\sum_{(h,l)\in\mathcal P_j}m_l
 \int L_A(y)V_l(x-y)^2{\bf1}_{G_{hl}^c}(x,y)\,dy .
\end{align*}
The second inequality uses \eqref{winlong}, \eqref{winlocal} and
bounded multiplicity at one depth. On the discarded set we have
$$
 S(t,x)^{q-1}\le H_0^{2-p}
 \left(V_h(x-y)^{p-2}+V_l(x-y)^{p-2}\right).
$$
By \eqref{scalar}, $\int V_h^p\le K$ for each window. Thus
H\"older's inequality at fixed $y$, followed by integration in $y$,
gives
\begin{equation}\label{winfirst}
 \int_{\Omega_t} S^{q-2}|T_j-T_j^0|^2\lesssim K H_0^{2-p} a_j,
 \quad |T_j^0|\lesssim H_0^2 S\sqrt{a_j}.
\end{equation}
The pointwise estimate follows from \eqref{wincut}, the uniform
kernel mass bound and \eqref{winsum}.

\subsection{The remaining families and the recursion}

For each remaining family $k\ne i$ choose the windows at the same
depth. Let $J_R(y)=R^n J(Ry)$ be a nonnegative integrable majorant
of the heat kernel at time $t=R^{-2}$, with $\widehat J$ compactly
supported. Here $J$ denotes a function independent of the matrix in
\eqref{winlift}. Such a majorant is obtained by taking in each
coordinate the sum of two squared sinc functions separated by half
the zero spacing. The sum is bounded below by a positive multiple
of $(1+|y_\ell|)^{-2}$, so a constant times the product dominates
the Gaussian. Write
$$
 W_h^2=m_h^{-1}J_R*|U_h|^2
$$
for the windows of this family. Then
\begin{equation}\label{winother}
 f_k\lesssim\sum_{h\text{ in }k}m_h W_h^2,\quad
 \int W_h^p\lesssim K .
\end{equation}
Indeed, expand the square of the sum of the windows before convolution
by $J_R$. Only frequency differences of size $O(R)$ contribute and
within each scalar component $\Delta g=B\Delta z$. Hence each window
interacts with only boundedly many others. Bound each cross term
using Cauchy--Schwarz against the positive kernel. The moment bound
follows from \eqref{scalar} and averaging.

Exclude from $\Omega_t$ the points at which for some $k\ne i$,
$$
 \sum_{h\text{ in }k}m_h W_h^2{\bf1}_{\{W_h>H_1\sqrt S\}}>c_\nu S .
$$
By \eqref{winother}, $f_k\ge\nu S$ allows $c_\nu>0$ to be chosen so
that outside this exceptional set the complementary sum for each
family is at least $c_\nu S$. On the set excluded by family $k$,
multiply the displayed inequality by $S^{q-1}$ and use
$S^{q-1} W_h^2\le H_1^{2-p}W_h^p$ on its large terms. Summing over
families gives an integral of $S^q$ at most $C_\nu K H_1^{2-p}$ on
the exceptional set. By \eqref{winfirst} its cost in the weighted
square integral for $T_j^0$ is at most
$C_\nu K H_0^4 H_1^{2-p}a_j$.

On the remaining set $b=p/(r+1)\le2$, so the lower bound on the
complementary sum implies
$$
 1\lesssim_{\nu,H_1} S^{-b/2}\sum_{h\text{ in }k} m_h W_h^b
 \quad(k\ne i).
$$
Use one such inequality per remaining family. In the two principal
windows, Cauchy--Schwarz with the measures $c_{hl}L_A(y)\,dy$ gives
$$
 |T_j^0(x)|^2\lesssim
 \sqrt{a_j}\sum_{(h,l)\in\mathcal P_j}c_{hl}
 \int L_A(y)V_h(x-y)^2 V_l(x-y)^2{\bf1}_{G_{hl}}(x,y)\,dy .
$$
By \eqref{wincut}, lowering both powers to $b$ costs at most
$H_0^{4-2b}S^{2-b}$. After multiplication by $S^{q-2}$ the total
power of $S$ is
$$
 q-2+2-b-(r-1)b/2=0 .
$$
For $r=1$ there are no remaining families or exclusions and the
identity still holds. Drop the indicators and integrate in $x$.
For each fixed $y$, pair and choice of the other windows,
\eqref{winraise} applies, since $J_R$ has fixed mass. Sum the
remaining window masses in each family, integrate $L_A$ and use
\eqref{winsum} once more. The cost is bounded by
$C_{\nu,H_0,H_1} M_{r+1}a_j$.

Combining these estimates with \eqref{winsmall} and summing in $j$
bounds the left side of \eqref{target} by
$$
 C K\omega_*^{q-1}
 +C_{\nu,\omega_*}K\left(H_0^{2-p}+H_0^4 H_1^{2-p}\right)
 +C_{\nu,\omega_*,H_0,H_1}M_{r+1}.
$$
For fixed $\nu$ take $\omega_*$ small, then $H_0$ large and then $H_1$
large to make the total coefficient of $K$ arbitrarily small.
All estimates are uniform in $u$, so we may integrate in $2\,du/u$
over $[1,2)$. In \eqref{energy} first fix the allowable fraction
of discarded energy in \eqref{detect} so that this part is absorbed
on the left. With the resulting finite list fix the geometry and
tolerances as above. The cutoff parameter $\theta$ and the balance
parameter $\nu$ may then be taken small before prescribing the
coefficient in \eqref{target}. Only the additive constant and the
coefficient of $M_{r+1}$ may grow as these choices are made. This
proves the lower-rank inequality in \eqref{recursion}.

\section{Uniform approximation of the observation form}\label{control}

We turn to Theorem~\ref{obs}. We use the reduction to lower dimensional
frequency lattices of Burq and Zhu \cite{BZ}. For a real metric the time
frequencies need not have a common period. We localize in the spatial
frequencies alone, averaging over the positions of a finite box. After
modulation, a sequence of such boxes gives a problem with a varying drift.
The bounded pairings of this drift with integer frequencies determine the
lattice for the next step.

Write $X=\T_{2\pi}^d=\R^d/(2\pi\Z)^d$ with Haar probability measure,
$D=-i\nabla$ and $Q_G(\xi)=\xi^TG\xi$. We take $\lambda I\le G\le LI$
and $b\in\R^d$. Throughout the observability argument we use
$$
 p=2+1/d,\quad m=2p/(p-2)=4d+2,\quad r=p/(p-2)=2d+1.
$$
In particular $1/m+1/p=1/2$ and $1/r+2/p=1$. Time norms refer to
$[0,T]$ unless an interval is specified.

\subsection{Propagation and perturbation estimates}

For a real $W\in L^m(X)$ let
$$
 H^W=Q_G(D)+b\cdot D+W,\quad U^W(t)=\exp(-itH^W).
$$
For fixed $G,b$ the free operator $H^0$ is self-adjoint on $H^2(X)$
by Fourier expansion, with graph norm equivalent to the $H^2$ norm.
Since $d(1/2-1/p)=d/m<1$, Sobolev embedding and interpolation give
$$
 \|Wu\|_2\le\|W\|_m\|u\|_p
 \lesssim_d\|W\|_m\|u\|_{H^1}
 \le\eps\|H^0u\|_2+C_{\eps,G,b,W}\|u\|_2 .
$$
Thus $H^W$ is self-adjoint on the same domain by the Kato--Rellich
theorem. Its resolvent is compact by the compact embedding of $H^2$
in $L^2$. The estimate
$|\langle Wu,u\rangle|\lesssim_d\|W\|_m\|u\|_{H^1}\|u\|_2$ and the
corresponding bound for the first order term also show that $H^W$ is
bounded below. The lower spectral bound may depend on $b$.

In contrast, for $\|W\|_m,\|W'\|_m\le M$ the estimates
\begin{equation}\label{ctlpert}
 \begin{aligned}
 \|U^W f\|_{L^p_{t,x}}&\le C_M\|f\|_2,\\
 \|(U^W-U^{W'})f\|_{L^\infty_t L^2_x\cap L^p_{t,x}}
 &\le C_M\|W-W'\|_m\|f\|_2
 \end{aligned}
\end{equation}
hold with $C_M$ depending only on $M,d,T,\lambda,L$. In fact the first
estimate for $W=0$ follows from Theorem~\ref{strich} by rescaling space
and time by $2\pi$. The drift translates the solution by $-tb$.
For $d=1$ we can see the estimate directly. With $G=1$ the fourth
moment over a full period with probability measure is bounded by
$2\|f\|_2^4$, since the sum and the sum of the squares of two integers
determine the unordered pair. For $G\ge\lambda$ a change of time
and subdivision into periods give a fourth moment bound with factor
$2(T+2\pi/\lambda)$ on $[0,T]$ with Lebesgue measure. This suffices for
$p=3$.

On a subinterval $J=[t_0,t_1]$ the free estimate and Minkowski's
inequality give
$$
 \left\|\int_{t_0}^t U^0(t-s)F(s)\,ds\right\|_{L^p(J\times X)}
 \le C\|F\|_{L^1(J;L^2(X))}.
$$
For $u=U^W f$ the right side with $F=Wu$ is at most
$CM|J|^{1-1/p}\|u\|_{L^p(J\times X)}$.
First take $f\in H^2(X)$ so that this norm is finite by invariance
of the operator domain and continuity in its graph norm. In Duhamel's
formula choose $|J|$ small enough to absorb the last term. Unitarity
allows us to repeat the estimate on a fixed finite partition of
$[0,T]$. Density gives the first estimate in \eqref{ctlpert}.
For the second use
$$
 (U^W(t)-U^{W'}(t))f
 =-i\int_0^t U^W(t-s)(W-W')U^{W'}(s)f\,ds .
$$
The same argument with the first estimate and unitarity bounds the
integral in both norms. The identity extends from the common domain
by these bounds. The estimates also hold for negative times on $[-T,0]$.

For a primitive sublattice $\Lambda$ of $\Z^d$ write
$H_\Lambda=\{f\in L^2(X):\operatorname{supp}\widehat f\subset\Lambda\}$.
The multiplier $\Pi_\Lambda$ of symbol $1_\Lambda$ averages over the
compact subgroup of $X$ annihilated by all characters in $\Lambda$.
It is a contraction on every $L^s$, $1\le s\le\infty$. Write
$V_\Lambda=\Pi_\Lambda V$, $U_{G,\Lambda,b}=U^{V_\Lambda}$ and
\begin{equation}\label{ctlform}
 \mathcal O_{G,\Lambda,b}(f)
 =\int_0^T\int_X w(t,x)|U_{G,\Lambda,b}(t)f(x)|^2\,dx\,dt .
\end{equation}
Translations in the annihilator commute with $H^{V_\Lambda}$, so
$H_\Lambda$ is invariant under this group of propagators. For data in
$H_\Lambda$ the weight can therefore be replaced by
$w_\Lambda=\Pi_\Lambda w$, with projection in $x$ only.

On bounded subsets of $L^m(X)\times L^r([0,T]\times X)$, changing the
pair $(V,w)$ to $(V',w')$ changes \eqref{ctlform} by at most
\begin{equation}\label{ctlapprox}
 C\left(\|V-V'\|_m+\|w-w'\|_r\right)\|f\|_2^2
\end{equation}
uniformly in $G,\Lambda,b$. This follows from \eqref{ctlpert},
H\"older's inequality and
$\left||u|^2-|v|^2\right|\le(|u|+|v|)|u-v|$.
We may thus approximate $V$ by real trigonometric polynomials and $w$
by functions with finite spatial Fourier support and smooth coefficients
in time. Also $\mathcal O_{G,\Lambda,b}(f)$ is uniformly continuous in
$f$ on the unit ball, by the first bound in \eqref{ctlpert}.

\subsection{Uniqueness for a fixed propagator}

Suppose $U^W(t)f$ vanishes on a set of positive space-time measure.
We show that $f=0$, using the time analyticity argument of
\cite[Section~4]{BZ}. Choose a real $\sigma$ with $H^W+\sigma\ge0$.
The function
$$
 v(t,x)=(t-i)^{-1}e^{-it\sigma}U^W(t)f(x)
$$
belongs to $L^2(\R\times X)$ and its temporal Fourier transform is
supported in $(-\infty,0]$. Indeed
$(t-i)^{-1}=i\int_0^\infty e^{-s}e^{-its}\,ds$, so the support
assertion holds for each finite spectral sum. The squared norm of
the error is $\pi$ times the squared norm of the omitted part of $f$.
By Plancherel and Fubini, for almost every $x$ the function $v(\cdot,x)$
is the boundary value of a Hardy $H^2$ function on the lower half-plane.
Boundary uniqueness on a set of positive measure implies that this
function vanishes identically whenever the original zero set has a time
section of positive measure at $x$, up to a null set of $x$.

Consequently there is a fixed $A\subset X$ of positive measure with
$1_A U^W(t)f=0$ for almost every $t\in\R$, hence for all $t$ by
strong continuity. For any eigenvalue $\alpha$ of $H^W$ we have
$$
 \frac1S\int_0^S e^{it\alpha} U^W(t)f\,dt\longrightarrow P_\alpha f
 \quad\text{in }L^2(X)\quad (S\to\infty),
$$
where $P_\alpha$ is the spectral projection. This follows first for
finite spectral sums and then by contractivity of the averages.
In particular $P_\alpha f$ vanishes on $A$.

In a coordinate chart write
$P_\alpha f(x)=e^{-i(G^{-1}b)\cdot x/2}v_0(x)$. The conjugated
operator is $Q_G(D)+W-b^TG^{-1}b/4$. A linear change of variables
reduces the eigenvalue equation to $-\Delta v_1+W_1v_1=0$ with
$W_1\in L^m_{\rm loc}$. To include $d=1,2$ we may extend $v_1,W_1$
independently of additional variables up to dimension three in a
product chart. In dimension $d'=\max(d,3)$ the extended potential
belongs locally to $L^{d'/2}$. A density point of the zero set is
a point of infinite order vanishing by the argument of de Figueiredo
and Gossez \cite{FG}, recalled in \cite[Appendix~A]{BZ}. Strong unique
continuation \cite{JK} applies, since the local solution is in $H^2$
and in particular in $W^{2,2d'/(d'+2)}_{\rm loc}$. Applying the local
conclusion in overlapping charts gives $P_\alpha f=0$ everywhere.
Completeness of the spectral projections proves uniqueness.

\subsection{Averaging spatial frequency projections}

Let $P_{k,R}$ be the Fourier projection onto
$k+\{0,\ldots,R-1\}^d$ for $k\in\Z^d$ and positive integers $R$.
Suppress the indices in \eqref{ctlform}. We have
\begin{equation}\label{ctlavg}
 \begin{aligned}
 R^{-d}\sum_{k\in\Z^d}\|P_{k,R}f\|_2^2&=\|f\|_2^2,\\
 \left|\mathcal O(f)-R^{-d}\sum_{k\in\Z^d}\mathcal O(P_{k,R}f)\right|
 &\le\eta(R)\|f\|_2^2 ,
 \end{aligned}
\end{equation}
where $\eta(R)\to0$ uniformly in $G,\Lambda,b$. The first identity
counts each frequency exactly $R^d$ times. By this identity and
\eqref{ctlapprox} the total approximation cost in the second line
is at most twice that in \eqref{ctlapprox}. It suffices to prove
convergence for each fixed pair of polynomial approximations.

All free propagation factors are diagonal and unimodular in Fourier
coordinates. The $l$-th term of the iterated Duhamel formula has time
simplex of volume $t^l/l!$, and projection of the potential only deletes
Fourier coefficients. Thus the matrix entries of the propagator at
frequencies $u,v\in\Z^d$ are bounded in absolute value by $B(u-v)$,
where
$$
 B=\sum_{l=0}^\infty\frac{T^l}{l!}|\widehat V|^{*l}\in\ell^1(\Z^d)
$$
and the zeroth convolution power is the unit mass at zero. The absolute
values of the entries of the observation form are therefore bounded by
$B_*(u-v)$ with $B_*=T\check B*(\sup_t|\widehat w(t,\cdot)|)*B\in\ell^1$,
where $\check B(u)=B(-u)$ and the Fourier transform is spatial.
In the averaged form each entry is multiplied by the proportion of
windows containing $u$ that also contain $v$. This proportion is
$\prod_{\nu=1}^d(1-|u_\nu-v_\nu|/R)_+$.
By Young's inequality the norm of the difference is at most
$$
 \sum_{h\in\Z^d}B_*(h)
 \left(1-\prod_{\nu=1}^d(1-|h_\nu|/R)_+\right),
$$
which tends to zero by dominated convergence. This proves \eqref{ctlavg}.

\section{Limits of finite windows and observability}\label{ctlrank}

\subsection{The resonant sublattice of a sequence of drifts}

For $k\in\Z^d$ write $e_k(x)=e^{ik\cdot x}$. Conjugation by $e_k$ gives
\begin{equation}\label{ctlmod}
 \mathcal O_{G,\Lambda,b}(e_k h)
 =\mathcal O_{G,\Lambda,b+2Gk}(h),
\end{equation}
since the remaining change in the generator is the scalar
$Q_G(k)+b\cdot k$. To apply this identity to a translated frequency
window we need the limit of the form for data in a fixed window but
with possibly unbounded drifts.

Suppose $G_j\to G$ and $1_{\Lambda_j}\to1_{\Lambda_0}$ pointwise
on $\Z^d$. Such convergence can be arranged by subsequence extraction
under the ellipticity bounds. The limit is a subgroup and is primitive.
Indeed if a positive integer multiple of $k$ belongs to $\Lambda_0$,
it eventually belongs to all $\Lambda_j$, and so does $k$.
Let $h_j\in H_{\Lambda_j}$ be unit vectors with Fourier supports in
a fixed finite set, and assume $h_j\to h$ in $L^2$. On that set
the lattices agree with $\Lambda_0$ for all large $j$.

For any sequence $c_j\in\R^d$ pass to a further subsequence on which,
for every $k\in\Lambda_0$, either $c_j\cdot k$ converges in $\R$ or
$|c_j\cdot k|\to\infty$. The group
$$
 \Gamma=\{k\in\Lambda_0:c_j\cdot k\text{ has a finite limit}\}
$$
is primitive by the same integer multiple test. The limits define an
additive function on $\Gamma$, hence agree with $c\cdot k$ there for
some $c\in\R^d$, by extension from a lattice basis. Decompose the
finite Fourier sum $h$ according to the distinct cosets of $\Gamma$
in $\Lambda_0$ that meet its support,
$$
 h=\sum_\alpha e_{k_\alpha}h_\alpha,\quad
 k_\alpha\in\Lambda_0,\quad h_\alpha\in H_\Gamma .
$$

\begin{lemma}\label{ctllimit}
Under these assumptions,
\begin{equation}\label{ctlprofile}
 \lim_{j\to\infty}\mathcal O_{G_j,\Lambda_j,c_j}(h_j)
 =\sum_\alpha\mathcal O_{G,\Gamma,c+2Gk_\alpha}(h_\alpha).
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{ctlpert} we may replace $h_j$ by $h$. We first work with
the polynomial approximations used for \eqref{ctlavg}. Project the
weight to $\Lambda_j$ as in \eqref{ctlform}. Since both the potential
and the weight now have finite spatial spectra, for all large $j$
their projections agree with $V_{\Lambda_0}$ and $w_{\Lambda_0}$.

Write $d_j=c_j-c$. In the moving coordinates
$$
 v_j(t,x)=(U_{G_j,\Lambda_j,c_j}(t)h)(x+td_j)
$$
the drift is $c$, the potential is $V_{\Lambda_0}(x+td_j)$ and the
observation weight is $w_{\Lambda_0}(t,x+td_j)$. We show that
$v_j(t)\to v(t)=U_{G,\Gamma,c}(t)h$ in $L^2(X)$ for each $t$.
At order $l$ in the Duhamel expansion, there are only finitely many
paths of spatial frequencies. For a path with successive potential
frequencies $m_1,\ldots,m_l\in\Lambda_0$ the additional phase on
$0<t_l<\cdots<t_1<t$ is
$$
 \exp\left(i\sum_{a=1}^l t_a d_j\cdot m_a\right).
$$
All the other factors converge uniformly on this simplex, since the
path is fixed and $G_j\to G$. If every $m_a\in\Gamma$, the additional
phase converges uniformly to one. If some $m_a\notin\Gamma$, the vector
$(d_j\cdot m_1,\ldots,d_j\cdot m_l)$ tends to infinity in norm.
The Riemann--Lebesgue lemma on $\R^l$, applied to the limiting amplitude
times the indicator of the simplex, gives a vanishing integral.
This uses the distinct integration variables even when the sum of
the oscillation frequencies stays bounded. The surviving terms are
exactly those of the evolution with potential $V_\Gamma$.
The norm of the term of order $l$ is at most
$(T\|V_{\Lambda_0}\|_\infty)^l/l!$, proving the stated convergence
and convergence in $L^2([0,T]\times X)$.

The translated weights are uniformly bounded for the fixed
approximation. We may therefore replace $|v_j|^2$ by $|v|^2$
in the observation integral at a cost tending to zero.
Expanding the weight in spatial frequencies and using the
one-dimensional Riemann--Lebesgue lemma in time now gives the limit
$\int_0^T\int_X w_\Gamma |v|^2\,dx\,dt$.
Each subspace $e_{k_\alpha}H_\Gamma$ is preserved by this evolution,
and the cross terms integrate to zero against $w_\Gamma$ by separation
of the cosets. In each diagonal term we may restore the original
weight, since the squared modulus has spectrum in $\Gamma$.
Apply \eqref{ctlmod} to obtain \eqref{ctlprofile} for the approximations.
Finally \eqref{ctlapprox} and $\sum_\alpha\|h_\alpha\|_2^2=1$ allow
passage to $V,w$ on both sides.
\end{proof}

\subsection{Induction on the rank}

\begin{proof}[Proof of Theorem~\ref{obs}]
The rank zero lower bound is $\int_0^T\int_X w\,dx\,dt>0$, since
the solution then has constant modulus. Assume that the assertion
holds with one constant $\delta>0$ for all ranks below $l$.
Suppose there are primitive sublattices $\Lambda_j$ of rank $l$,
metrics $G_j$ as above, drifts $b_j$ and unit vectors $f_j\in H_{\Lambda_j}$
such that $\mathcal O_j(f_j)\to0$, where
$\mathcal O_j=\mathcal O_{G_j,\Lambda_j,b_j}$.
After extraction let $G_j\to G$ and $1_{\Lambda_j}\to1_{\Lambda_0}$
as in Lemma~\ref{ctllimit}. The rank of $\Lambda_0$ is at most $l$,
since every finite subset eventually belongs to $\Lambda_j$.
Fix $R$ so large that $\eta(R)<\delta/4$ in \eqref{ctlavg}.

First suppose $\operatorname{rank}\Lambda_0<l$. For all sufficiently
large $j$ and every $k\in\Z^d$ we have
\begin{equation}\label{ctlbound}
 \mathcal O_j(P_{k,R}f_j)\ge(\delta/2)\|P_{k,R}f_j\|_2^2 .
\end{equation}
Indeed, otherwise take a sequence of windows violating this inequality.
Choose $\xi_j$ in the Fourier support of the corresponding projection.
Normalize that projection and multiply by $e_{-\xi_j}$ to obtain a unit
vector $h_j\in H_{\Lambda_j}$ with frequencies in $[-R,R]^d$.
By \eqref{ctlmod} its drift is now $c_j=b_j+2G_j\xi_j$. Extract
a strongly convergent subsequence of $h_j$ in this fixed finite
dimensional space and apply Lemma~\ref{ctllimit}. Since
$\Gamma\subset\Lambda_0$, the limit is at least
$\delta\sum_\alpha\|h_\alpha\|_2^2=\delta$, a contradiction.

Next suppose $\operatorname{rank}\Lambda_0=l$. A fixed basis of
$\Lambda_0$ eventually belongs to $\Lambda_j$, so primitivity and
equality of ranks give $\Lambda_j=\Lambda_0$ eventually.
Let $E$ be its real span and $P_E$ the orthogonal projection onto $E$.
Only $P_E b_j$ acts on $H_{\Lambda_0}$. By \eqref{ctlmod} we may change
this drift modulo the lattice $2P_E G_j\Lambda_0$, with a corresponding
modulation of $f_j$. The map $P_EG_j|_E$ has spectrum in $[\lambda,L]$,
so the images of a fixed lattice basis give fundamental parallelepipeds
of uniformly bounded diameter. We can therefore arrange that the
drifts are bounded. Relabeling the sequence, let $b_j\to b$ and
$f_j\rightharpoonup f$ in $L^2(X)$.

The propagators and their adjoints converge strongly for each fixed
$t\in[0,T]$. For the free groups this follows by convergence on each
Fourier mode. For a fixed trigonometric polynomial potential it follows
by the Duhamel series with its uniform factorial bound, and
\eqref{ctlpert} then gives the result for $V_{\Lambda_0}$.
Consequently the evolved $f_j$ converge weakly at each time to
$U_{G,\Lambda_0,b}(t)f$. Use weak lower semicontinuity with the bounded
weight $\min(w,N)$ at almost every time, then Fatou's lemma in time
and monotone convergence as $N\to\infty$. We obtain
$\mathcal O_{G,\Lambda_0,b}(f)=0$. Since $\{w>0\}$ has positive measure,
the uniqueness argument in Section~\ref{control} yields $f=0$.

In this case there are $B_R,J_R<\infty$ such that \eqref{ctlbound}
holds for $j\ge J_R$ and $|k|\ge B_R$. Otherwise select violating
windows with $j\to\infty$ and $|k|\to\infty$. Normalize and modulate
as before. Now $|\xi_j|\to\infty$ and
$$
 |P_E c_j|\ge 2\lambda|\xi_j|-|b_j|\longrightarrow\infty .
$$
The lattice $\Gamma$ in Lemma~\ref{ctllimit} must have rank below $l$,
as bounded pairings with a basis of $E$ would bound $P_E c_j$.
The same lower bound $\delta$ in \eqref{ctlprofile} contradicts
the choice of the windows. For the finitely many remaining $k$
we have $\|P_{k,R}f_j\|_2\to0$ by weak convergence to zero.

In either case \eqref{ctlavg} and \eqref{ctlbound} give
$\liminf_j\mathcal O_j(f_j)\ge\delta/2-\eta(R)>\delta/4$.
This proves the induction. Finally \eqref{ctlapprox} and a finite
cover give a uniform lower bound when the data $(V,w)$ vary in a
compact subset of the stated classes with $w\ge0$ and $w\ne0$.
\end{proof}

\subsection{Flat tori, the stationary estimate and exact control}

Let $A$ be a nonsingular real matrix. The substitution $x=Ay$ on
$X_A=\R^d/(2\pi A\Z^d)$ preserves normalized Haar measure and transforms
$-\Delta_x$ into $Q_G(D_y)$ with $G=A^{-1}A^{-T}$.
It preserves the integrability conditions on the potential and the
observation weight. Take $\Lambda=\Z^d$, $b=0$ and $w=1_{\mathcal E}$
for a measurable set $\mathcal E$ of positive measure in the time slab.
This gives observability on the original torus. In particular an open
cylinder $(0,T)\times\omega$ gives the higher dimensional estimate
asked for in \cite{BBZ}. For an observation set of positive measure
in the entire time axis times the torus, restrict to a bounded interval
of positive intersection and translate time by unitarity.

Write $H=-\Delta+V$ on this torus and $U(t)=e^{-itH}$.
For $u$ in the domain of $H$ and $\alpha\in\R$,
Duhamel's formula gives
$\|U(t)u-e^{-it\alpha}u\|_2\le t\|(H-\alpha)u\|_2$ for $t\ge0$.
Applying observability on $(0,1)\times\omega$ yields
$$
 \|u\|_2\lesssim\|u\|_{L^2(\omega)}+\|(H-\alpha)u\|_2
$$
uniformly in $\alpha$, for every fixed measurable $\omega$ of
positive measure.

\par\begingroup
\interlinepenalty=10000
For the control statement restrict again to
$\mathcal E\subset[0,T]\times X_A$ of positive measure.
The map $Bf=(U(t)f)|_{\mathcal E}$ from the spatial $L^2$
space to $L^2(\mathcal E)$ is bounded and bounded below.
Thus $B^*B$ is invertible and $B^*$ is onto.
For a control
$F\in L^2(\mathcal E)$ extended by zero, the solution of
$i\partial_t u=Hu+F$ satisfies
$$
 u(T)=U(T)\left(u(0)-iB^*F\right),\quad
 B^*F=\int_0^T U(-s)F(s)\,ds .
$$
Surjectivity gives exact control between arbitrary $L^2$ states.\par\endgroup

\subsection{A wider range of integrability exponents}
For $d\ge2$ the conclusion of Theorem~\ref{obs} also holds with
$V\in L^{m_0}$ and $w\in L^{r_0}$ whenever
$m_0>2d+2$ and $r_0>d+1$, with constants allowed to depend on
these exponents. Indeed choose $2<p<2+2/d$ close enough to the
upper endpoint that $m=2p/(p-2)\le m_0$ and $r=p/(p-2)\le r_0$.
On the finite measure spaces in question these inclusions give the
hypotheses used in Section~\ref{control} for this choice of $p$.
The Sobolev estimate still holds because $d/m<1$. All approximation,
uniqueness and compactness arguments use the same identities
$1/m+1/p=1/2$ and $1/r+2/p=1$ and the free estimate at this $p$.
This approximation argument for general metrics does not include
the two endpoint exponents.

\Needspace{23\baselineskip}
\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}